\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\DeclareMathOperator{\sgn}{sgn}

\title{Majority Dynamics on Graphs of Bounded Degree\\ Need Not Settle into Period Two}
\hypersetup{pdftitle={Majority Dynamics on Graphs of Bounded Degree Need Not Settle into Period Two},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In majority dynamics every vertex of a graph holds an opinion $+1$ or $-1$, and in each step all vertices adopt the majority opinion of their neighbours at the same time. On finite graphs every opinion ends in a cycle of period at most two. For infinite graphs with independent fair initial opinions, the same holds almost surely on unimodular random graphs and on graphs of bounded degree and slow growth, and it was conjectured for all graphs of bounded degree. We give graphs of bounded degree on which it does not hold:
\begin{itemize}[leftmargin=1.5em]
\item There are infinite connected graphs of bounded degree on which almost surely no opinion is eventually periodic, with any period.
\item There is such a graph of maximum degree $131$ on which the opinion of each vertex does not settle into period at most two with probability at least $0.106$.
\end{itemize}
The graphs are trees of small clusters. Information moves only towards the root, and a majority of many independent inputs amplifies small probabilities of change. For the first result we show that the opinions of a vertex at times far apart are almost independent.
\end{abstract}

\section{Introduction}
Let $G$ be a countable, connected, locally finite simple graph in which all degrees are odd. Each vertex $v$ holds an opinion $X_t(v)\in\{-1,+1\}$ at the times $t=0,1,2,\dots$, and
\begin{equation}\label{maj}
X_{t+1}(v)=\sgn\sum_{u\sim v}X_t(u)\qquad\text{for all $v$ at the same time.}
\end{equation}
There are no ties. We say that the opinion of $v$ \emph{settles} if $X_{t+2}(v)=X_t(v)$ for all large $t$, and that it is \emph{eventually periodic} if for some $P\ge1$ one has $X_{t+P}(v)=X_t(v)$ for all large $t$. On a finite graph all opinions settle, for every initial state \cite{GO}. On infinite graphs of bounded degree this remains true for every initial state if the graph grows slowly enough; see \cite{TT} and the references there. In general there are initial states for which it fails, for example on regular trees.

In \cite{BCOTT} the initial opinions are independent and uniform on $\{-1,+1\}$. A graph is said to have the \emph{almost sure period two property} if then almost surely all opinions settle. It is proved there that all unimodular transitive graphs have this property, and more generally unimodular random graphs, so for example all regular trees and all Cayley graphs. An infinite graph without the property is given as well. Its degrees are unbounded, and Conjecture~1.3 of \cite{BCOTT} states that every graph of bounded degree has the almost sure period two property. The following graphs do not have it.

\paragraph{The graph $G_b$.} Let $b$ be even. Take an infinite tree of clusters, where a cluster is an independent set of vertices and adjacent clusters are completely joined (Figure~\ref{fig}). A $C$-cluster has one vertex and one child, a $Y$-cluster. A $Y$-cluster has three vertices and one child, a $D$-cluster. A $D$-cluster has two vertices and $b$ children, all of them $C$-clusters. The root is a $C$-cluster. The degrees are $5$ in $C$-clusters ($3$ at the root), $3$ in $Y$-clusters and $b+3$ in $D$-clusters.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,v/.style={circle,draw,fill=black,inner sep=1.3pt},e/.style={line width=.4pt},lab/.style={font=\small}]
\newcommand{\unit}[3]{
\node[v](#1c)at(#2,#3){};
\foreach\i/\dx in{1/-.45,2/0,3/.45}{\node[v](#1y\i)at(#2+\dx,#3-.8){};\draw[e](#1c)--(#1y\i);}
\foreach\i/\dx in{1/-.25,2/.25}{\node[v](#1d\i)at(#2+\dx,#3-1.6){};\foreach\j in{1,2,3}\draw[e](#1y\j)--(#1d\i);}}
\unit{r}{0}{0}
\foreach\n/\x in{a/-4,b/-1.5,z/4}{\unit{\n}{\x}{-3}\foreach\i in{1,2}\draw[e](rd\i)--(\n c);
\foreach\dx in{-.5,-.2,.5}\foreach\i in{1,2}\draw[e](\n d\i)--(\x+\dx,-5.2);}
\node at(1.3,-3){$\cdots$};\node at(1.3,-4.6){$\cdots$};
\node[lab,anchor=west]at(4.9,0){$C$: $1$ vertex};
\node[lab,anchor=west]at(4.9,-.8){$Y$: $3$ vertices};
\node[lab,anchor=west]at(4.9,-1.6){$D$: $2$ vertices, $b$ children};
\node[lab,anchor=west]at(4.9,-3){$C_1,\dots,C_b$};
\end{tikzpicture}
\caption{The first levels of $G_b$.}\label{fig}
\end{figure}

\begin{theorem}\label{t1}
\begin{enumerate}[(a)]
\item There is a $b_0$ such that for every even $b\ge b_0$, almost surely no opinion of a vertex of $G_b$ is eventually periodic. In particular no opinion settles.
\item For $b=400$ the opinion of each vertex of $G_b$ is not eventually periodic with probability at least $0.30$, and for $b=800$ with probability at least $0.52$. Almost surely this holds for infinitely many vertices.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{t2}
There is an infinite connected graph of maximum degree $131$ on which the opinion of each vertex does not settle with probability at least $0.106$. Almost surely infinitely many opinions do not settle.
\end{theorem}

\paragraph{Idea.} A cluster of type $C$ or $Y$ has more vertices below it than above it, so after the first step it copies the cluster below, and information there moves only towards the root. A $D$-cluster takes the majority of $b$ independent signals that come from below. The $Y$-cluster above it matters only if this vote is nearly tied. If each signal changes between two times with probability $p$, then for large $b$ the majority changes with probability close to $\arccos(1-2p)/\pi$, which is larger than $p$ for $0<p<1/2$. So changes do not die out. For Theorem~\ref{t1}(a) we show that the values of a $D$-cluster at times far apart are almost independent. The covariance of two votes is at most about $2/\pi$ times the covariance one level below, up to the influence of near ties that last for many steps, and these are very rare.

\paragraph{Relation to the known theorems.} No random choice of the root makes $G_b$ a unimodular random graph. To see this, let each vertex of a $D$-cluster send mass $1$ to the next $D$-cluster above it, split equally over its two vertices. If $\pi_l$ is the probability that the root lies in a $D$-cluster of level $l$, counted from the top, unimodularity would give $\pi_{l+1}=b\,\pi_l$ for all $l$, so $\pi_l=0$. The same transport to adjacent clusters excludes the other types. The balls of $G_b$ grow by a factor of order $b$ in three steps, while the maximum degree is $b+3$, which is faster than the growth conditions for period two allow. Whether the property holds on all transitive graphs, and what the smallest possible degree of an example is, are open questions. The constant $b_0$ is not explicit, and for $b=400$ we do not show that the probability is equal to $1$.

\section{Reduction to one recursion}\label{red}
Vertices of the same cluster have the same neighbours, so each cluster is constant at all times $t\ge1$. We write $C(t),Y(t),D(t)$ for these values. For $t\ge1$,
\begin{align*}
Y(t+1)&=\sgn(2D(t)+C(t))=D(t)&&\text{($D$ the child and $C$ the parent of $Y$)},\\
C(t+1)&=\sgn(3Y(t)+2D'(t))=Y(t)&&\text{($Y$ the child and $D'$ the parent of $C$, if any)},\\
D(t+1)&=\sgn\Bigl(\sum_{i\le b}C_i(t)+3Y(t)\Bigr)&&\text{($C_i$ the children and $Y$ the parent of $D$)}.
\end{align*}
So $Y(t)=D(t-1)$ for $t\ge2$ and $C_i(t)=D_i(t-2)$ for $t\ge3$, where $D_i$ is the $D$-cluster below $C_i$. Hence
\begin{equation}\label{rec}
D(t+1)=\sgn\Bigl(\sum_{i\le b}D_i(t-2)+3D(t-1)\Bigr),\qquad t\ge3.
\end{equation}

Let the \emph{branch} of a $D$-cluster $D$ consist of $D$, its parent $Y$, the parent $C$ of $Y$ and everything below $D$.

\begin{lemma}\label{ind}
The process $(D(t))_{t\ge1}$ is a function of $X_0$ on the branch of $D$. The processes $D_1,\dots,D_b$ below a common $D$-cluster are independent, and all these processes have the same law, which is symmetric under a change of sign.
\end{lemma}
\begin{proof}
The branch is joined to the rest of the graph only by the edges between $C$ and its parent. They influence $C(1)$ only, since $C(t+1)=Y(t)$ for $t\ge1$. The value $C(1)$ could influence only $Y(2)$, but $Y(2)=D(1)$. Finally $Y(1)$ depends on $X_0$ on $C$ and $D$, and the children of $D$ see $X_0$ on $D$, which belongs to the branch. This proves the first claim. The branches of $D_1,\dots,D_b$ are disjoint, and the branches of all $D$-clusters are isomorphic. The dynamics commutes with a global change of sign, which preserves the law of $X_0$.
\end{proof}

\section{The probability of a change does not decay}\label{flip}
For $j,s\ge1$ let $f_j(s)=\Pb(D(s)\ne D(s+2j))$. By Lemma~\ref{ind} it is the same for all $D$-clusters. For $p\in[0,1]$ let $(e_i,e_i')$, $i\le b$, be independent pairs of signs, each with $\Pb(++)=\Pb(--)=\frac{1-p}2$ and $\Pb(+-)=\Pb(-+)=\frac p2$. Put $S=\sum e_i$, $S'=\sum e_i'$ and
\[
g_b(p)=\Pb(S\ge4,\,S'\le-4)+\Pb(S\le-4,\,S'\ge4).
\]

\begin{lemma}\label{step}
For all $j,s\ge1$ we have $f_j(s+3)\ge g_b(f_j(s))$. Moreover $f_j(1)\ge g_b(r_j)$ for some $r_j\ge\frac14$.
\end{lemma}
\begin{proof}
By symmetry the pairs $(D_i(s),D_i(s+2j))$ have the law above with $p=f_j(s)$. By \eqref{rec}, $D(s+3)$ and $D(s+3+2j)$ are the signs of $S+3D(s+1)$ and $S'+3D(s+1+2j)$. If $|S|,|S'|\ge4$, the last terms do not matter, and the first claim follows.

For the second claim, $D(1)$ is the sign of $\sum_iC_i(0)$ plus three opinions of $X_0$ on $Y$, and $D(1+2j)$ is the sign of $\sum_iC_i(2j)+3Y(2j)$. The pairs $(C_i(0),C_i(2j))$ are independent with a common symmetric law, so $f_j(1)\ge g_b(r_j)$ with $r_j=\Pb(C_i(0)\ne C_i(2j))$. Let $d,d'$ be the vertices of $D_i$. For $j=1$, the value $C_i(2)=Y_i(1)=\sgn(X_0(d)+X_0(d')+C_i(0))$ differs from $C_i(0)$ exactly if $X_0(d)=X_0(d')=-C_i(0)$, so $r_1=\frac14$. For $j\ge2$ we have $C_i(2j)=D_i(2j-2)$, and $C_i(0)$ enters the process $D_i$ only through $Y_i(1)$. On the event $X_0(d)=X_0(d')$, of probability $\frac12$, the value $Y_i(1)$ does not depend on $C_i(0)$. So given this event $C_i(0)$ is a fair sign independent of $D_i$, and $r_j\ge\frac14$.
\end{proof}

Let $\varphi(p)=\arccos(1-2p)/\pi$. It is increasing on $[0,1]$ and strictly concave on $[0,\frac12]$, with $\varphi(0)=0$ and $\varphi(\frac12)=\frac12$. So $\varphi(p)>p$ for $0<p<\frac12$.

\begin{lemma}\label{clt}
As $b\to\infty$, $g_b\to\varphi$ uniformly on $[\frac14,1]$.
\end{lemma}
\begin{proof}
Let $p_b\to p$ in $[\frac14,1]$. By the central limit theorem $(S,S')/\sqrt b$ tends in law to a centred Gaussian pair $(Z,Z')$ with variances $1$ and covariance $1-2p$, degenerate for $p=1$. Since $4/\sqrt b\to0$ and $\Pb(Z=0)=\Pb(Z'=0)=0$, we get $g_b(p_b)\to\Pb(ZZ'<0)=\varphi(p)$. As $\varphi$ is continuous, this gives uniform convergence.
\end{proof}

\begin{lemma}\label{dbl}
Suppose that $f_j(1+3k)\ge q$ for all $k\ge k_0$ and all $j$ divisible by $3$. Then the opinion of each vertex is with probability at least $2q$ not eventually periodic.
\end{lemma}
\begin{proof}
Let $R\ge1$, $m\ge2$, $k\ge k_0$ and $T_i=1+3k+6Ri$ for $0\le i<m$. Then $T_i\equiv1$ modulo $3$ and $T_{i'}-T_i=2j$ with $j=3R(i'-i)$. Let $N$ be the number of $i$ with $D(T_i)=1$. The number of pairs $i<i'$ with $D(T_i)\ne D(T_{i'})$ is $N(m-N)$. It is at most $m^2/4$, and $0$ if all $D(T_i)$ agree. So
\[
q\,\frac{m(m-1)}2\le\E N(m-N)\le\frac{m^2}4\,\Pb(\text{the values }D(T_i)\text{ are not all equal}),
\]
and the last probability is at least $2q(1-\frac1m)$. If $D$ is eventually periodic with a period that divides $6R$, then the $D(T_i)$ are all equal for all large $k$. By Fatou's lemma the event $A_R$ that there is such a period has probability at most $1-2q(1-\frac1m)$ for every $m$, so at most $1-2q$. Every period divides $6M!$ for large $M$, and the events $A_{M!}$ increase with $M$. So $D$ is eventually periodic with probability at most $1-2q$. Since $Y(t)=D(t-1)$ and $C(t)=D(t-2)$ for $t\ge3$, where $D$ is the next $D$-cluster below, the same holds for every vertex.
\end{proof}

\section{Explicit degrees}
Let $K$ be the number of $i$ with $e_i\ne e_i'$, which is binomial with parameters $b$ and $p$. Given $K=k$ we have $S=U+V$ and $S'=U-V$, where $V$ and $U$ are independent sums of $k$ and $b-k$ independent fair signs. The sums $S,S'$ have opposite signs and absolute values at least $4$ exactly if $|V|\ge|U|+4$. So $g_b(p)=\E h(K)$ with $h(k)=\Pb(|V|\ge|U|+4)$. Let $a(k)=\min_{k\le i\le b}h(i)$ and $G(p)=\E a(K)$. Since $a$ is nondecreasing and $K$ is stochastically increasing in $p$, the function $G$ is nondecreasing, and $g_b\ge G$. By Lemma~\ref{step}, $f_j(1)\ge G(\frac14)$, and $f_j(1+3k)\ge q$ implies $f_j(4+3k)\ge G(q)$.

\begin{proof}[Proof of Theorem~\ref{t1}(b)]
Iterate $G$ from $G(\frac14)$ in exact rational arithmetic, rounding down to multiples of $1/1000$ in each step. The values are monotone, decreasing for $b=400$ and increasing for $b=800$, and they are constant from some step on, at a $q$ with $G(q)\ge q$, namely $q=0.152$ for $b=400$ and $q=0.264$ for $b=800$. So $f_j(1+3k)\ge q$ for all large $k$ and all $j$. Lemma~\ref{dbl} gives the probabilities $0.304$ and $0.528$.

For the last claim consider the ray of first children from the root, and at each of its $D$-clusters take the $D$-cluster below the second child. These infinitely many $D$-clusters have disjoint branches, so the events that they are not eventually periodic are independent, with probabilities bounded below. By the second Borel-Cantelli lemma infinitely many of them occur almost surely.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t2}]
Take the same tree with $b=42$ and clusters of $3$, $5$ and $4$ vertices for $C$, $Y$ and $D$. The degrees are $9$ for $C$ ($5$ at the root), $7$ for $Y$ and $3b+5=131$ for $D$. For $t\ge1$ we have $Y(t+1)=\sgn(4D(t)+3C(t))=D(t)$ and $C(t+1)=\sgn(5Y(t)+4D'(t))=Y(t)$. Lemma~\ref{ind} holds with the same proof, and
\[
D(t+1)=\sgn\Bigl(3\sum_{i\le b}D_i(t-2)+5D(t-1)\Bigr),\qquad t\ge3.
\]
A sum $S$ of $b$ signs is even, and $|3S|\ge6>5$ unless $S=0$. So $f_1(s+3)\ge g(f_1(s))$, where $g$ is defined as $g_b$ with $2$ in place of $4$, and the minorant $G$ is obtained in the same way with $|V|\ge|U|+2$.

For the start, $D(1)=\sgn(T+W)$, where $T$ and $W$ are the sums of $X_0$ over the $3b$ vertices of the children and over $Y$. Further $D(3)=\sgn(3S'+5D(1))$ with $S'=\sum_iC_i(2)$, and $C_i(2)=Y_i(1)$ is the sign of the sum of $X_0$ over $C_i$ and $D_i$. So $f_1(1)=\Pb(S'\ne0,\ \sgn S'\ne\sgn(T+W))$, which is a finite sum, and exact arithmetic gives $f_1(1)=0.2616\ldots$. For $q=0.10671$ exact arithmetic gives $G(q)\ge q$. So $f_1(1+3k)\ge q$ for all $k\ge0$. By Fatou's lemma $D(1+3k)\ne D(3+3k)$ for infinitely many $k$ with probability at least $q$, and then $D$ does not settle. The same holds for the other vertices, since they copy a $D$-cluster with a delay. Infinitely many opinions that do not settle are obtained as in the proof of Theorem~\ref{t1}(b).
\end{proof}

\section{Almost surely no opinion is periodic}
In this section we prove Theorem~\ref{t1}(a). Let $\rho(t,s)=\E D(t)D(s)=1-2\Pb(D(t)\ne D(s))$. Only even differences $s-t$ are used. Put $S(t)=\sum_{i\le b}D_i(t)$, so that $D(t)=\sgn(S(t-3)+3D(t-2))$ for $t\ge4$ by \eqref{rec}. We have $D(t)=\sgn S(t-3)$ unless $|S(t-3)|\le2$, which we call a \emph{near tie}. Constants $c$ are absolute and may change from line to line, and $n=b-1$.

\subsection{Tools}
All values $D(t)$ are increasing functions of the independent signs $X_0$. So every family of values of $D$-clusters at times $t\ge1$ is associated, that is, increasing functions of the family have nonnegative covariances \cite{EPW}. In particular $\rho\ge0$.

\begin{lemma}\label{cov}
Let $U,V$ be sign vectors such that $(U,V)$ is associated, and let $f(U)$ and $g(V)$ change by at most $O_a$ and $O_c'$ under a flip of the coordinate $a$ of $U$ or $c$ of $V$. Then
\[
|\operatorname{Cov}(f,g)|\le\tfrac14\sum_{a,c}O_aO_c'\operatorname{Cov}(U_a,V_c).
\]
\end{lemma}
\begin{proof}
Let $F=\frac12\sum O_aU_a$ and $\Gamma=\frac12\sum O'_cV_c$. Then $F\pm f$ and $\Gamma\pm g$ are increasing. Adding $\operatorname{Cov}(F-f,\Gamma+g)\ge0$ and $\operatorname{Cov}(F+f,\Gamma-g)\ge0$ gives $\operatorname{Cov}(f,g)\le\operatorname{Cov}(F,\Gamma)$. Replace $f$ by $-f$ for the other sign.
\end{proof}

\begin{lemma}\label{mix}
Let $t_1,\dots,t_m$ be distinct times of the same parity with $\rho(t_i,t_{i'})\le e$ for $i\ne i'$, and let $h=m2^me$. Then $(D(t_1),\dots,D(t_m))$ takes every sign vector with probability between $(1-h)2^{-m}$ and $(1+h)2^{-m}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{cov}, applied to one value and the product of $l-1$ others, the mean of a product of $l\ge2$ of these values is at most $(l-1)e$ in absolute value, and for $l=1$ it is $0$. Expand the indicator of the sign vector in products and sum over the $2^m$ subsets.
\end{proof}

So for $h\le1$ the law in Lemma~\ref{mix} is a mixture with weight $1-h$ on the uniform law. Among $n$ independent copies at least $M$ have independent fair values at all $m$ times, where $M$ is binomial with parameters $n$ and $1-h$. Given which copies these are and given the values of the others, the $m$ sums over the copies are independent, and each takes each value with probability at most $\sqrt{2/(\pi M)}$, the bound for the central binomial probability.

\subsection{Correlations become small}
\begin{lemma}\label{small}
For every $e>0$ there is a $b_1$ such that for every even $b\ge b_1$ one has $\rho(t,t+2j)\le e$ for all $j\ge1$ and all $t\ge t_0$, where $t_0$ does not depend on $j$.
\end{lemma}
\begin{proof}
We have $1-2\varphi(p)=\frac2\pi\arcsin(1-2p)$. By Lemmas~\ref{step} and~\ref{clt} there are $\eta_b\to0$ such that $\rho(t,s)\le\frac12$ implies
\[
\rho(t+3,s+3)\le\tfrac2\pi\arcsin\rho(t,s)+\eta_b\le\tfrac23\rho(t,s)+\eta_b ,
\]
where we used that $\arcsin$ is convex on $[0,\frac12]$ and $\arcsin\frac12=\frac\pi6$. So it suffices that $\rho(t,t+2j)\le\frac13+o(1)$ for $t=1,2,3$, uniformly in $j$, as $b\to\infty$. Then the bound $\frac12$ persists, and the limit superior of $\rho$ is at most $3\eta_b$.

\emph{$t=1$.} By Lemma~\ref{step}, $\Pb(D(1)\ne D(1+2j))\ge g_b(r_j)$ with $r_j\ge\frac14$, and $\varphi(\frac14)=\frac13$.

\emph{$t=3$.} $D(3)$ is the sign of $\sum_iY_i(1)+3Y(2)$, and $D(3+2j)$ the sign of $S(2j)+3D(1+2j)$. With probability $\frac12$ the two vertices of $D_i$ have different initial opinions. Then $Y_i(1)=C_i(0)$ is a fair sign. It enters the process $D_i$ only through $Y_i(1)$ in the update to time $2$, and this matters only if the sum of the $b$ children of $D_i$ at time $1$, which then are independent fair signs, is at most $3$ in absolute value. So the pairs $(Y_i(1),D_i(2j))$ are independent with a common symmetric law, and they differ with probability at least $\frac14-cb^{-1/2}$. The proof of Lemma~\ref{clt} works on $[\frac15,1]$ as well and gives the claim.

\emph{$t=2$.} $D(2)$ is the sign of $\sum_iC_i(1)+3Y(1)$, and $C_i(1)$ is the sign of the sum of $X_0$ over $Y_i$ and $D$. Without a near tie $D(2+2j)$ is the sign of $S(2j-1)$, which does not depend on $X_0$ on $D$. If both vertices of $D$ have the initial opinion $x$, then $C_i(1)=x$ with probability $\frac78$ independently for all $i$, so $D(2)=x$ up to probability $o(1)$, and this case contributes $o(1)$ to $\rho$. If they differ, $C_i(1)$ is the majority of $X_0$ on $Y_i$. These three opinions enter the process $D_i$ only in the update to time $1$, where they matter only if the sum of the initial opinions of the $b$ children of $D_i$ is at most $3$ in absolute value. So $C_i(1)$ and $D_i(2j-1)$ differ with probability $\frac12+O(b^{-1/2})$, and as in Lemma~\ref{clt}, given this case, $D(2)$ and $D(2+2j)$ differ with probability $\varphi(\frac12)+o(1)=\frac12+o(1)$.
\end{proof}

\subsection{One step for long time differences}
Let $R(l)=\lim_{T\to\infty}\sup\{\rho(t,t+2j):t\ge T,\,j\ge l\}$, which is nonincreasing in $l$. Fix $k\ge1$. For large $t$ let $f_t$ be the value at time $t$ of the recursion $D(u)=\sgn(S(u-3)+3D(u-2))$ started with $D(t-2k)=1$. So $f_t$ is an increasing function of the values $D_i(t-3-2a)$ with $0\le a<k$, and $f_t=D(t)$ unless there are near ties at all times $t-3-2a$, $0\le a<k$. Let $p_k$ be the limit superior in $t$ of the probability of this event. For $A\ge0$ let $q_A$ be the limit superior in $t$ of the probability that $|S-D_i|\le3$ at all times $t-3-2a$, $0\le a\le A$. The sum $S-D_i$ over $n$ children is odd. These limits superior are also taken over the modified families in the next proof.

\begin{lemma}\label{one}
For $l>k$ we have $R(l)\le\kappa_kR(l-k)+8p_k$ with
\[
\kappa_k=b\,\sup\sum_{a,c<k}\Pb(O_a\ne0,\ O'_c\ne0).
\]
Here $O_a\ne0$ is the event that for some values of $D_i$ at the other times a change of $D_i(t-3-2a)$ changes $f_t$, $O'_c\ne0$ is the same event for $s=t+2j$ with $j\ge l$, and the supremum is a limit superior as in the definition of $R$.
\end{lemma}
\begin{proof}
Since $D$ and $f$ differ with probability at most $p_k+o(1)$ and $\E D=0$, the means of $D(t)D(s)$ and $f_tf_s$ differ by at most $4p_k+o(1)$, and $|\E f_t\,\E f_s|\le4p_k^2+o(1)\le4p_k+o(1)$. So $\rho(t,s)\le\operatorname{Cov}(f_t,f_s)+8p_k+o(1)$. Let $U_i$ and $V_i$ be the values of $D_i$ that enter $f_t$ and $f_s$. The pairs $(U_i,V_i)$ are independent with a common law. Replace them one after another by pairs with independent halves of the same laws. In the end the covariance is $0$. Each replacement changes it by the mean of the covariance over $(U_i,V_i)$ given the other children, some of which are already modified. By Lemma~\ref{cov} with $O_a,O_c'\in\{0,2\}$ the change is at most $\sum_{a,c}\Pb(O_a\ne0,O'_c\ne0)\,\rho(t-3-2a,s-3-2c)$, and these times have differences at least $2(l-k+1)$.
\end{proof}
For a modified child the two halves are independent, so Lemma~\ref{mix} holds for it with $2h$ in place of $h$.

\begin{lemma}\label{kap}
There are an absolute $e_0>0$ and a $b_2$ such that $R(1)\le e_0$ and $b\ge b_2$ imply $q_2\le cn^{-3/2}$ and, for $2\le k<l$,
\[
\kappa_k\le0.69+b\sum_{2\le A<k}(2A+1)\,q_A .
\]
\end{lemma}
\begin{proof}
Let $N_a$ and $N'_c$ be the sums over the other $n$ children at the times $t-3-2a$ and $s-3-2c$. As $l>k$, all these times are distinct, and they have the same parity. If $O_a\ne0$, then $|N_u|\le3$ for $0\le u\le a$, since otherwise the sign at that step depends neither on child $i$ nor on earlier values. The same holds for $O'_c$.

Let $a=c=0$, and suppose first that $|N_1|,|N'_1|\ge5$. Then the values $W,W'$ at the times $t-2$ and $s-2$ are the signs of $N_1$ and $N_1'$, and $O_0\ne0$ and $O'_0\ne0$ mean $N_0=-3W$ and $N'_0=-3W'$. By the remark after Lemma~\ref{mix} for four times with $h\le ce_0$, the probability is at most $\E\min(1,\frac2{\pi M})$ with $M$ binomial with parameters $n$ and $1-h$. This is at most $0.68/b$ for small $e_0$ and large $b$, since $\frac2\pi<0.637$. Otherwise there are three near ties at distinct times, which has probability at most $cn^{-3/2}$. The same bound holds for $a,c\le1$ with $(a,c)\ne(0,0)$, and for the event in the definition of $q_2$. For $A=\max(a,c)\ge2$ the probability is at most $q_A$, and there are $2A+1$ such pairs.
\end{proof}

\subsection{Iteration}
\begin{proposition}\label{dec}
There is a $b_0$ such that $R(l)\to0$ as $l\to\infty$ for every even $b\ge b_0$.
\end{proposition}
\begin{proof}
Let $L_0$ be a large absolute integer with $2^{-L_0}\le e_0$, now with $e_0$ from Lemma~\ref{kap}. Put $L_j=2^jL_0$, $\epsilon_j=2^{-L_j}$, so that $\epsilon_{j+1}=\epsilon_j^2$, and
\[
m_j=\lfloor L_j/2\rfloor,\qquad g_0=1,\qquad k_j=g_jm_j,\qquad g_{j+1}=g_j+k_j\lceil3L_j\rceil .
\]
By Lemma~\ref{small}, $R(1)\le\epsilon_0$ for large $b$. We show $R(g_j)\le\epsilon_j$ by induction on $j$, for all $b\ge b_0$ with $b_0$ independent of $j$.

(i) \emph{Near ties.} Suppose $R(g_j)\le\epsilon_j$. Consider the times $t-3-2a$ with $a=0,g_j,\dots,(m_j-1)g_j$. For large $t$ their pair correlations are at most $2\epsilon_j$, so Lemma~\ref{mix} applies, also to modified children, with (including the factor $2$) $h\le4m_j2^{m_j}\epsilon_j\le2L_j2^{-L_j/2}\le2^{-L_j/4}$. Given $M\ge n/4$, all $m_j$ sums are at most $3$ in absolute value with probability at most $(4\sqrt{8/(\pi n)})^{m_j}$. Further $\Pb(M<n/4)\le2^nh^{3n/4}\le2^{-nL_j/8}$. As $m_j\ge0.4L_j$ and $L_j\ge L_0$, both bounds are at most $n^{-5}\epsilon_j^{20}$ for large $b$, uniformly in $j$. Hence $p_{k_j}\le n^{-5}\epsilon_j^{19}$, and $q_A\le n^{-5}\epsilon_j^{19}$ for all $A\ge k_j$.

(ii) \emph{Sizes.} We have $g_{j+1}\le g_j(1+4L_j^2)$, so $g_j\le1/\epsilon_j$ for all $j$ by induction, and $k_{j+1}\le L_{j+1}/\epsilon_{j+1}\le\epsilon_j^{-4}$.

(iii) \emph{The factor.} Let $k=k_j$. By Lemma~\ref{kap}, and (i) for the indices $i<j$,
\[
\kappa_k\le0.69+ck_0^2\,b\,n^{-3/2}+b\sum_{i<j}k_{i+1}^2n^{-5}\epsilon_i^{19}\le0.69+ck_0^2b^{-1/2}+b\,n^{-5}\sum_i\epsilon_i^{11}\le0.7
\]
for large $b$, uniformly in $j$. Here $k_0=m_0$ is an absolute constant.

(iv) \emph{The step.} Apply Lemma~\ref{one} with $k=k_j$ exactly $\lceil3L_j\rceil$ times, starting from $l=g_{j+1}$. Each time $l>k$, and the last application leads to $g_j$. So $R(g_{j+1})\le0.7^{3L_j}\epsilon_j+27\epsilon_j^{19}$. Since $0.7^3<2^{-1.5}$, the first term is at most $\epsilon_j^{2.5}$, and the sum is at most $\epsilon_j^2=\epsilon_{j+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t1}(a)]
Let $b\ge b_0$ be even, $P\ge1$ and $m\ge2$. Let $x$ be the probability that $D(t+P)=D(t)$ for all large $t$. For every $g\ge1$ the values at the times $t,t+2Pg,\dots,t+2P(m-1)g$ then agree for all large $t$. By Proposition~\ref{dec} and Lemma~\ref{mix} the probability that they agree is, for large $t$, at most $2^{1-m}(1+m2^me(g))$ with $e(g)\to0$ as $g\to\infty$. So $x\le2^{1-m}$ for every $m$, and $x=0$. There are countably many periods and $D$-clusters, so almost surely no $D$-cluster is eventually periodic. The other vertices copy a $D$-cluster with a delay.
\end{proof}

\section*{Computations}
The exact computations, and simulations that compare \eqref{rec} with the dynamics \eqref{maj} on finite parts of the graphs with up to $962\,406$ vertices, are available at \url{https://github.com/ssenge/LAIF/tree/main/laif/majority-dynamics-period-two}. The simulations cover early times only and are not used in the proofs.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}